\RequirePackage{fix-cm}
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts,mathrsfs}}
\usepackage{xcolor}
\usepackage[expansion=false]{microtype}

\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}

\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\usepackage{flushend}
\SetMathAlphabet{\mathsf}{normal}{OT1}{cmss}{m}{n}
\hypersetup{pdftitle={Factorial locality and resource bounds for harmonic Gibbs reservoirs},pdfauthor={Mark Gladden},pdfsubject={Nonlinear commutator amplitude converse and completely positive constructions}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\om}{\omega_\beta}
\newcommand{\cL}{\mathcal L}
\title{Factorial locality and resource bounds for harmonic Gibbs reservoirs}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
How rapidly can the spatial influence of an exact thermal reservoir decay? For a gapped one-dimensional harmonic target with squared-frequency Laurent symbol of maximal displacement $d$, we prove a sharp factorial threshold in a specified target-state commutator-amplitude norm. Translation-invariant or fixed finite-period bounded moment data with positive noise, satisfying explicit Gaussian target identities, cannot obey an envelope $\exp[-a|r|\log(2+|r|)+O(|r|)]$ with $a>2/d$. The result applies to nonlinear reservoirs when their moment/domain and convergence hypotheses are verified; it is not a general existence theorem for unbounded generators. Thermal poles force damping zeros whose density contradicts annular Jensen growth. A separately constructed invariant quasi-free Weyl-channel semigroup realizes the same moment data at $a=2/d$, with strong continuity in the thermal representation. Finite-range truncations have known actual invariant states and factorially decreasing state-error upper bounds. Finite-ring witnesses give lower bounds with explicit noise and moment budgets. For bounded-degree polynomial baths with compatible stationary output means, coefficient-to-noise ratios and local number moments of any order above half the output degree yield size-independent error floors. The unrestricted nonlinear stationary-state-error problem remains open. The results concern harmonic targets and the stated locality norm, not arbitrary interactions or energy-independent trace-norm mixing.
\end{abstract}\vspace{0.8em}}]

\section{Introduction}
A short-range oscillator Hamiltonian need not admit an exact Gibbs-preserving reservoir with compactly supported jumps. How rapidly must the remaining tails decay, and what accuracy is lost by truncating them? For a positive-temperature harmonic target, we separate the exact-locality question from finite-range approximation. Our converse bounds the fastest factorial decay of target-state jump commutators, including for nonlinear reservoirs that meet explicit moment hypotheses. A linear Weyl-channel construction attains the bound; its finite-range truncations have actual stationary states with controlled error.

Gaussian thermal semigroups and their complete-positivity constraints are well established~\cite{arxiv220705151,arxiv240610477}. Positive Gaussian closure for nonlinear coupling has also been studied: Lampo et al. treat quadratic Lindblad operators~\cite[Appendix B]{arxiv160406033}, and Kraus and Osborne derive a Gaussian variational projection for fermionic dissipative dynamics~\cite{arxiv12063102}. Our necessity argument evaluates a bosonic Gaussian target rather than assuming a Gaussian trajectory. It retains the full nonlinear commutator noise and the support of each positive contribution.

The construction uses an established locality mechanism. Cramer, Serafini, and Eisert give factorial harmonic propagation bounds whose leading spatial exponent, for kinetic matrix $I$ and potential matrix $W$, is $2/d$~\cite[Theorems 3 and 4]{arxiv08030890}. We use the same banded-matrix power-series mechanism for a thermal bath. The contribution here is the converse for positive nonlinear target noise, together with an exact completely positive construction attaining the same exponent in the specified amplitude norm. We make no first-result claim for factorial harmonic locality or Gaussian reservoir synthesis.

Zhang and Barthel already derive rational momentum-space stationary covariances from finite-range Laurent-polynomial drift and noise~\cite[Sec.~IV, Eq.~(7)]{arxiv220405346}; their quadratic class also admits specified Hermitian quadratic jumps. Our necessary constraints instead retain general nonlinear target commutator Grams, allow unrestricted coherent range within the bounded projected-drift class, and use thermal pole density to constrain noncompact factorial tails. Shiraishi, Nakagawa, and Mori obtain thermodynamically consistent quasi-local equations for number-conserving quadratic systems coupled to identical independent baths~\cite[discussion of Eq.~(9)]{arxiv250710080}. Their bath-correlation-controlled quasi-locality is compatible with our strict-support and factorial questions; it is not the same general $q/p$ construction.

Local conservation constraints~\cite{arxiv230102146} and general quasi-local stabilization~\cite{arxiv150607756} provide complementary contexts. Exact quantum Gibbs samplers with spatially dressed updates~\cite{arxiv231109207,arxiv240405998,arxiv250520064} do not conflict with a strict-support obstruction. Neither noncommutativity alone nor a short-range interacting Hamiltonian satisfies the assumptions of the theorem below.

Sections~\ref{sec:model}--\ref{sec:attain} establish the sharp tail result. Sections~\ref{sec:approx}--\ref{sec:resources} distinguish approximation from exact support and derive resource-conditioned error bounds, including explicit polynomial coefficient and number-moment conditions. Section~\ref{sec:disorder} treats the limited disorder extension and its countercontrol. Appendices supply interpolation, moment, and certificate details.

\section{Targets and admissible reservoirs}\label{sec:model}
Let $[q_i,p_j]=i\delta_{ij}$, set $\hbar=1$, and write $\mathsf r=(q,p)$ with
\begin{equation}
H_W=\tfrac12(p^Tp+q^TWq),\qquad
\Omega=\begin{pmatrix}0&I\\-I&0\end{pmatrix}.
\end{equation}
On a finite ring the target is $\rho_\beta=Z^{-1}e^{-\beta H_W}$. On the infinite chain it is the centered quasi-free thermal state $\om$, not a trace-class density operator. Throughout $0<\beta<\infty$. Its symmetrized covariance is
\begin{equation}\label{eq:cov}
\begin{aligned}
V_\beta&=\diag(g_\beta(W),Wg_\beta(W)),\\
g_\beta(x)&=\frac{\coth(\beta\sqrt{x}/2)}{2\sqrt{x}}.
\end{aligned}
\end{equation}
For the tail theorem, $W$ is a convolution operator with
\begin{equation}\label{eq:symbol}
\begin{gathered}
w(z)=\sum_{j=-d}^{d}w_jz^j,\quad w_{-j}=w_j\in\R,\quad w_d\ne0,\\
d\ge1,\qquad 0<w_-\le w(e^{ik})\le w_+<\infty.
\end{gathered}
\end{equation}
Thus $d$ is the greatest displacement in the \emph{squared-frequency} matrix in the fixed site metric. It is not a jump diameter. Two reference targets used below are
\begin{equation}\label{eq:targets}
\begin{aligned}
W_{\rm ord}&=\mu^2I+\kappa(2I-\mathsf S-\mathsf S^{-1}),\\
F&=mI+\kappa(2I-\mathsf S-\mathsf S^{-1}),\quad W_{\rm sq}=F^2,
\end{aligned}
\end{equation}
where $\mathsf S$ shifts one site and $\mu,m,\kappa>0$. These are distinct Hamiltonians with $d=1$ and $d=2$, respectively.

We use the Heisenberg generator convention
\begin{equation}\label{eq:generator}
\cL(O)=i[K,O]+\sum_a\left(J_a^\dagger OJ_a-\tfrac12\{J_a^\dagger J_a,O\}\right).
\end{equation}
The total coherent Hamiltonian $K$ may differ from $H_W$ and may be nonlinear. Canonical derivatives mean translation derivations on the stated domain:
\begin{equation}\label{eq:canonicalderivative}
\partial_{q_j}O=i[p_j,O],\qquad \partial_{p_j}O=-i[q_j,O].
\end{equation}
Thus $\partial_l\mathsf r_i=\delta_{li}I$; for Weyl-ordered polynomials these are the ordinary derivatives of their symbols. We separate a moment-data theorem from its application to a dynamics. The following hypotheses fix the latter's meaning rather than asserting existence for every formal expression~\eqref{eq:generator}.

\paragraph{Moment and domain hypotheses.}
\begin{enumerate}
\item[(H1)] On the infinite chain let $E=\ell^2(\Z;\R^2)$ with symplectic form $f^T\Omega g$, and let $\mathfrak A=\operatorname{CCR}(E,\Omega)$ be the full Weyl $C^*$-algebra. Our convention is $\mathcal W(f)\mathcal W(g)=e^{-if^T\Omega g/2}\mathcal W(f+g)$. The target has characteristic function $\om(\mathcal W(f))=e^{-f^TV_\beta f/2}$. Its regular GNS representation is $(\pi_\beta,\mathcal H_\beta,\xi_\beta)$. Fields $\mathsf r(f)$ are the Stone generators of $s\mapsto\pi_\beta\mathcal W(sf)$. Finite rings use the usual finite-mode Schr\"odinger representation and faithful Gibbs density.
\item[(H2)] For a claimed nonlinear reservoir, a conservative UCP semigroup and its moment action must be supplied separately. Invariance means $\om\circ\Phi_t=\om$ on its bounded algebra. Its needed moment extension is defined on $1,\mathsf r_i,\mathsf r_i\mathsf r_j$ and the outputs below, as forms on an explicitly supplied dense invariant domain $\mathscr D$. The domain must include the target cyclic vector (or the corresponding finite thermal moment vectors). Products, adjoints and canonical derivatives used below are defined there. Target differentiation is justified and identifies the expectations of the moment outputs. When target invariance is assumed, it yields $\om(B_i)=0$ and $\om(\cL(\mathsf r_i\mathsf r_j))=0$. These are moment-domain requirements, not membership in a norm-generator domain.
\item[(H3)] The Lindblad product identity~\eqref{eq:product} and Gaussian integration by parts in Lemma~\ref{lem:gram} hold for these outputs. Each commutator has finite target squared norm; the sums of its Gram contributions converge absolutely entrywise. The matrix $A_{ij}=\om(\partial_j B_i)$ extends to a bounded real operator on $E$. The Gram defines a bounded positive operator on its complexification. Since $V_\beta$ is bounded, each spatial pairing in $AV_\beta$ and $V_\beta A^T$ is absolutely convergent by $\ell^2$ Cauchy--Schwarz. The identities hold first on finitely supported vectors and hence as bounded-operator identities.
\item[(H4)] The data and their commutator representation are translation covariant, or have a fixed period $p$. After the finite averaging described below, the bounded operators commute with one-site shifts. Fourier transforms are then $L^\infty$ matrix multipliers; products in the moment identities mean their almost-everywhere operator products. No distributional product or merely formal Fourier symbol is used.
\end{enumerate}
We call a reservoir \emph{moment-admissible} after (H1)--(H3) have been checked for it; (H4) is an additional hypothesis of the infinite-chain converse, not of the inhomogeneous finite-ring witnesses. Its algebra and continuity must be specified when existence is claimed. The converse itself needs only the bounded data and identities, not a semigroup. The construction in Section~\ref{sec:attain} is given on $\mathfrak A$ with strong continuity after $\pi_\beta$; no normal extension to every bounded operator is asserted. For stationary-state error, output moments must be justified in both states; stationarity is required in the actual invariant state, and in the target only where expressly assumed.

For translation covariance write $J_{x,a}=\tau_xJ_{0,a}$ and define
\begin{equation}\label{eq:profile}
u(r)^2=\sum_{a,\alpha=q,p}\om\!\left([J_{0,a},\mathsf r_{r,\alpha}]^\dagger[J_{0,a},\mathsf r_{r,\alpha}]\right).
\end{equation}
This is an amplitude, not a squared noise weight or an unbounded-operator norm. The theorem may equivalently use Hilbert-space Gram vectors in place of realized jump commutators. For linear jumps it is their coefficient norm. It concerns the given localized representation, not optimization over all jump labelings. For period $p$, choose representative centers $c=0,\ldots,p-1$, set $J_{c+mp,a}=\tau_{mp}J_{c,a}$, and define $u_c(r)$ using $J_{c,a}$ and $\mathsf r_{c+r,\alpha}$. Require one envelope for all $c$ and positive cell-averaged noise. Arbitrary aperiodic and zero-density infinite baths are not covered.

\paragraph{Averaging data only.}
For a site translation or reflection let $U$ be its real orthogonal action on $E$, acting identically on $q,p$. It preserves $V_\beta,\Omega$. Replace $(A,D,G)$ by the finite average of $(UAU^T,UDU^T,UGU^T)$. The target identities, positivity, noise density and support are preserved. A period-$p$ average over $p$ shifts has Gram vectors given by the translated original vectors with weights $p^{-1/2}$; its centered profile has squared norm $p^{-1}\sum_cu_c(r)^2$. Reflection adds vectors at $r$ and $-r$ with weights $2^{-1/2}$. Thus the envelope survives. On a finite ring average over its $N$ shifts in the same way. We never claim that a convex sum of unbounded generators generates a new conservative semigroup.

\paragraph{Optional strong local commutant condition (LC).}
For the scalarity corollary only, require that zero target canonical-commutator norms for a finite-support jump imply that its closed realization strongly commutes with every local Weyl unitary, and that its affiliated commutant in the local irreducible Schr\"odinger factor is scalar. Mere core commutation is not substituted for this condition. The positive-temperature target is faithful on each finite-site factor, so zero target norm forces the stated local commutators to vanish. Condition (LC) holds for bounded local operators whose Weyl conjugation orbits are norm differentiable with zero derivatives; those orbits are then constant. It also holds for finite Weyl-ordered polynomial jumps on the Schwartz core: the canonical derivatives vanish as polynomials, leaving only the constant coefficient. No such conclusion is asserted for arbitrary closed unbounded operators.

\section{The exact target Gram identity}\label{sec:gram}
Put $B_i=\cL(\mathsf r_i)$ and
\begin{equation}\label{eq:gramdef}
\begin{aligned}
A_{ij}&=\om(\partial_jB_i),\\
G_{ij}&=\sum_a\om([J_a,\mathsf r_i]^\dagger[J_a,\mathsf r_j]),\quad D=\Rea G.
\end{aligned}
\end{equation}
The full matrix $G$ is positive semidefinite. A jump supported on a set $X$ contributes a positive matrix supported on the two quadratures of $X$. Its dissipative contribution to $A$ also vanishes outside pairs of sites in $X$.

\begin{lemma}[Target identities]\label{lem:gram}
Under (H1)--(H3), for the centered Gaussian target,
\begin{equation}\label{eq:gram}
\begin{aligned}
\dot V\big|_{\om}&=AV_\beta+V_\beta A^T+D,\\
G&=D-\tfrac i2(A\Omega+\Omega A^T)\succeq0.
\end{aligned}
\end{equation}
The second identity does not require target stationarity.
\end{lemma}
\begin{proof}
The assumed target integration-by-parts identity gives
$\frac12\om(\{O,\mathsf r_j\})=\sum_l(V_\beta)_{lj}\om(\partial_lO)$.
Apply this to the two drift terms in
\begin{equation}\label{eq:product}
\begin{split}
&\cL(\mathsf r_i\mathsf r_j)-B_i\mathsf r_j-\mathsf r_iB_j\\
&\hspace{3em}=\sum_a[J_a,\mathsf r_i]^\dagger[J_a,\mathsf r_j].
\end{split}
\end{equation}
The symmetric part gives the covariance formula. The antisymmetric part uses $\cL(i\Omega_{ij}I)=0$ and gives the imaginary Gram part. Positivity is the sum-of-squares definition, not a closure approximation.
\end{proof}
No nonlinear trajectory is replaced by a Gaussian one. In particular, uniqueness and mixing of a Gaussian surrogate do not transfer to the original generator. Zero noise is the unconditional conclusion from positivity. Scalarity of finite-support jumps additionally uses (LC). Positive noise remains an explicit hypothesis for quasi-local unbounded jumps.

\section{A sharp factorial converse}\label{sec:converse}
Let $D_0$ denote the on-site two-quadrature block of the translation-invariant noise kernel and set $\eta=\tr D_0$.
\begin{theorem}[Factorial amplitude threshold]\label{thm:sharp}
For the target~\eqref{eq:symbol}, let bounded real moment data $A,D$ and bounded $G\succeq0$ satisfy
\[
AV_\beta+V_\beta A^T+D=0,\qquad
G=D-\tfrac i2(A\Omega+\Omega A^T).
\]
Assume a translation-covariant or fixed-period Gram representation as in (H4), with $0<\eta<\infty$. If its amplitude profile obeys
\begin{equation}\label{eq:envelope}
u(r)\le C\exp[-a|r|\log(2+|r|)+B|r|]\quad(r\in\Z),
\end{equation}
then $a\le2/d$. In particular this applies to stationary nonlinear reservoirs meeting (H1)--(H4). No range restriction is imposed on their bounded projected coherent drift. The linear Weyl-channel construction below realizes such data at $a=2/d$; this is not a common-core existence theorem for nonlinear competitors.
\end{theorem}
The converse excludes compact support and Gaussian-in-distance tails when $\eta>0$, whereas the attaining factorial bath satisfies every fixed exponential upper envelope after changing its constant. For the squared profile $u(r)^2$, the corresponding leading exponent is $4/d$. The theorem does not require a nonzero coefficient at every distance.

\subsection{Localization of the nonlinear noise}
Translation invariance and Cauchy--Schwarz give
\begin{equation}\label{eq:convolution}
|G_{0\alpha,r\delta}|\le\sum_{x\in\Z}u(-x)u(r-x).
\end{equation}
Convexity of $t\log(2+t)$ controls the sum between the endpoints; the exterior terms are summable. For each $a'<a$, the Gram coefficients obey an envelope of the same form with $a'$. Splitting a distance in half changes $r\log r$ only by $O(r)$, so the leading exponent is not halved. The Gram and diffusion Laurent symbols are holomorphic on $\C^*$.

\subsection{Coherent control and thermal poles}
Average the moment and Gram data with spatial reflection as above, preserving positive noise density and the tail exponent. The physical Fourier matrices $A(k)$ and $D(k)$ are then real almost everywhere. Since the reflected block has two quadratures,
\begin{equation}\label{eq:gamma}
\gamma(k):=\Ima G_{qp}(k)=-\tfrac12\tr A(k).
\end{equation}
The holomorphic continuation of $\gamma$ uses the imaginary parts of the \emph{real-space coefficients}. It is not pointwise complex conjugation of $G(z)$ off the circle.

Multiplying the $qq$ stationarity equation by $w$ and adding the $pp$ equation yields
\begin{equation}\label{eq:poles}
b(z):=w(z)D_{qq}(z)+D_{pp}(z)
=4w(z)g_\beta(w(z))\gamma(z).
\end{equation}
Equations~\eqref{eq:gamma}--\eqref{eq:poles} follow directly from the bounded data identities almost everywhere on the circle. No separate Hessian theorem or tail estimate for $A$ is needed. The two sides of~\eqref{eq:poles} are analytic in a neighborhood of that circle, so the almost-everywhere equality is an analytic identity. Positivity and $w>0$ imply that $\gamma\equiv0$ would force $\eta=0$.

The thermal factor is meromorphic despite its square-root notation:
\begin{equation}\label{eq:stieltjes}
g_\beta(w)=\frac1{\beta w}+\frac2\beta\sum_{n\ge1}\frac1{w+s_n},\qquad
s_n=(2\pi n/\beta)^2.
\end{equation}
Equation~\eqref{eq:poles} continues meromorphically from the circle. Since $b$ is holomorphic, every sufficiently large-$n$ root of $w(z)=-s_n$ must be a zero of $\gamma$. There are $d$ simple exterior roots with
\begin{equation}\label{eq:roots}
|z_{n,j}|\sim(s_n/|w_d|)^{1/d}.
\end{equation}
This follows by rescaling the leading term $w_dz^d$; the remaining Laurent terms are smaller. Different $n$ give distinct roots. The required exterior zero count inside radius $L$ therefore grows as $\Omega(L^{d/2})$ (Fig.~\ref{fig:poles}). The $n=0$ pole is unnecessary and is removed by the factor $w$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{thermal_zeros.pdf}
\caption{Forced exterior zeros of the damping for $\beta=1$. The ordinary symbol is $3-z-z^{-1}$; the square symbol is $(3-z-z^{-1})^2$. Exact scalar root formulas determine the counts. Dashed asymptotes are $L^{1/2}/(2\pi)$ and $L/\pi$. The figure illustrates the $d/2$ zero-density exponent, not a numerical proof of the converse.}\label{fig:poles}
\end{figure}

\subsection{Annular growth gives the contradiction}
The coefficient envelope implies
\begin{equation}\label{eq:growth}
\log\max_{|z|=L}|\gamma(z)|=O(L^{1/a'})\qquad(L\to\infty).
\end{equation}
Indeed, maximizing $r\log L-a'r\log r+B'r$ gives $r=O(L^{1/a'})$. Negative Laurent powers are uniformly bounded for large $L$.

Disk Jensen cannot be applied across the possible essential singularity at zero. Choose an inner circle $|z|=r_0$ on which $\gamma$ has no zeros, write $M(t)$ for the circle mean of $\log|\gamma(e^{t+i\theta})|$, and let $c_0$ be its inner winding number. Integrating the circle-mean slope (the winding number)~\cite[pp.~1--2]{lurie2018jensen} gives annular Jensen, for outer radii avoiding zeros and with multiplicities,
\begin{equation}\label{eq:jensen}
\begin{split}
\sum_{r_0<|z_j|<L}\log\frac{L}{|z_j|}
={}&M(\log L)-M(\log r_0)\\
&-c_0\log(L/r_0).
\end{split}
\end{equation}
The right side is $O(L^{1/a'}+\log L)$. The required zeros inside $L/2$ contribute at least $\log2$ each, giving $\Omega(L^{d/2})$ on the left. If $a>2/d$, choosing $2/d<a'<a$ is a contradiction. This proves the converse in Theorem~\ref{thm:sharp}.

\section{An attaining completely positive bath}\label{sec:attain}
Set $t=\beta/4$ and choose a finite-range row factor $Q^\dagger Q=W$. Scalar Fej\'er--Riesz factorization~\cite[Sec.~1, p.~2]{dritschel2009} provides one for a positive one-dimensional Laurent symbol; $Q$ may be rectangular or complex. For the ordinary chain, on-site rows $\mu I$ and edge rows $\sqrt\kappa(\mathsf S-I)$ give an explicit real factor. Define entire functions of $W$,
\begin{equation}\label{eq:CT}
C=\sum_{n\ge0}\frac{t^{2n}W^n}{(2n)!},\qquad
T=\sum_{n\ge0}\frac{t^{2n+1}W^n}{(2n+1)!},
\end{equation}
and one jump per row of
\begin{equation}\label{eq:exactjumps}
J^{(1)}=Cp-iWTq,\qquad J^{(2)}=Q(Tp-iCq).
\end{equation}
Their dissipative drift and diffusion are
\begin{equation}\label{eq:exactAD}
\begin{aligned}
A_D&=-\diag(\Gamma,\Gamma),\quad \Gamma=2WCT,\\
D&=\diag(C^2+WT^2,W(C^2+WT^2)),\\
\Gamma(w)&=\sqrt w\sinh(\beta\sqrt w/2).
\end{aligned}
\end{equation}
The identities $C^2+WT^2=\cosh(\beta\sqrt W/2)$ and $D=2\diag(\Gamma,\Gamma)V_\beta$ prove stationarity. Complete positivity follows from the jumps, and the modal Gram determinant is
\begin{equation}\label{eq:det}
w(C^2+wT^2)^2-(2wCT)^2=w(C^2-wT^2)^2=w>0.
\end{equation}
The first-moment damping has the positive lower bound
\begin{equation}\label{eq:floor}
\Gamma(w)\ge\sqrt{w_-}\sinh(\beta\sqrt{w_-}/2).
\end{equation}
Adding the physical $H_W$ preserves the target. In finite volume these are independent thermal loss/gain modes, so the full Gibbs state, not merely its covariance, is the unique normal invariant state.

Since $(W^n)_{ij}=0$ when $dn<|i-j|$, the series~\eqref{eq:CT} begin at $n\ge\lceil|i-j|/d\rceil$. Their tails have a factorial denominator $(2n)!$ up to fixed index shifts. Multiplication by $W$ or $Q$ shifts spatial distance only by a fixed amount. Stirling's formula gives~\eqref{eq:envelope} at $a=2/d$. The following realization completes the moment-data sharpness assertion. This construction uses the established harmonic entire-function locality mechanism~\cite{arxiv08030890}; the converse establishes its optimal exponent for the present class.

Quasi-free maps and semigroups on CCR algebras have a classical literature~\cite{demoen1979,hellmich2010}. Hellmich gives the UCP criterion on the difference symplectic form, including degenerate forms~\cite[Sec.~4.1, Theorem~4.2]{hellmich2009thesis}. We prove the needed special case directly and specify its moment domain.

\begin{proposition}[Weyl-channel realization]\label{prop:weyl}
Let $A,D$ be the bounded real operators in~\eqref{eq:exactAD}, optionally including the physical drift $\Omega\diag(W,I)$. On $\mathfrak A=\operatorname{CCR}(E,\Omega)$ the maps
\begin{equation}\label{eq:weyl}
\begin{split}
\Phi_t(\mathcal W(f))&=e^{-f^TY_tf/2}\mathcal W(X_t^Tf),\\
X_t&=e^{At},\quad Y_t=\int_0^t X_sDX_s^T\,ds
\end{split}
\end{equation}
form a unital completely positive semigroup preserving $\om$. For every $a\in\mathfrak A$, $\pi_\beta(\Phi_t(a))$ is strongly continuous in $t$. Its weak polynomial moment action has drift $A$, diffusion $D$, and the jump Gram above.
\end{proposition}
\begin{proof}
The finite-time positivity matrix has the sign fixed by
\begin{equation}\label{eq:finiteCP}
Y_t+\tfrac i2(\Omega-X_t\Omega X_t^T)
=\int_0^t X_sGX_s^T\,ds\succeq0.
\end{equation}
Put $\Delta_t=\Omega-X_t\Omega X_t^T$ and $H_t=Y_t+i\Delta_t/2$. For any finite list $f_1,\ldots,f_m\in E$, the matrix $h_{jk}=f_j^TH_tf_k$ is positive semidefinite. With $a_j=e^{-f_j^TY_tf_j/2}$, the Weyl-positive kernel is
\begin{equation}\label{eq:gaussiankernel}
\begin{aligned}
K_{jk}&=e^{if_j^T\Delta_tf_k/2}e^{-(f_k-f_j)^TY_t(f_k-f_j)/2}\\
&=a_j e^{h_{jk}}a_k.
\end{aligned}
\end{equation}
The Schur product theorem and the exponential power series make $[e^{h_{jk}}]$ positive semidefinite. Thus the Gaussian function defines a state on the auxiliary Weyl algebra even when $\Delta_t$ is degenerate; this is the positive-kernel argument of Petz~\cite[Sec.~3.4, pp.~21--22]{petz2011ccr}, in our normalization. The assignment $\mathcal W_\Omega(f)\mapsto\mathcal W_\Omega(X_t^Tf)\otimes\mathcal W_{\Delta_t}(f)$ respects the Weyl relations. Slicing by that Gaussian state gives~\eqref{eq:weyl}, proving UCP without a nonlinear generator-sum theorem. The identities $X_{t+s}=X_tX_s$ and $Y_{t+s}=Y_t+X_tY_sX_t^T$ prove the semigroup law. The Lyapunov identity gives $Y_t=V_\beta-X_tV_\beta X_t^T$, hence target invariance.

Bounded $V_\beta$ makes $f\mapsto\pi_\beta\mathcal W(f)$ strongly continuous in the $\ell^2$ norm: first test on the dense Weyl translates of $\xi_\beta$ using the Gaussian characteristic function, then use uniform boundedness. Thus~\eqref{eq:weyl} is strongly continuous on Weyl generators and their finite linear spans; contractivity extends this to each $a\in\mathfrak A$.

Use the polynomial domain
\begin{equation}\label{eq:polynomialdomain}
\mathscr D_{\rm pol}=\operatorname{span}_{\C}\{\mathsf r(f_1)\cdots\mathsf r(f_n)\xi_\beta:
 n\ge0,\ f_j\in E\},
\end{equation}
including the empty product $\xi_\beta$. Bounded $V_\beta$ gives all mixed Wick moments. The Gaussian moment bounds make $\xi_\beta$ entire analytic for each field, so the Taylor polynomials for $\pi_\beta\mathcal W(f)\xi_\beta$ converge in norm. The cyclicity of $\xi_\beta$ therefore makes $\mathscr D_{\rm pol}$ dense. It is invariant under the fields and finite polynomial outputs below.

Define the moment action by differentiating~\eqref{eq:weyl} in finitely many real field parameters, tested between vectors in $\mathscr D_{\rm pol}$. Wick bounds justify these weak derivatives. This is a moment domain, not a norm-generator core. With $S(f,g)=\{\mathsf r(f),\mathsf r(g)\}/2$, differentiation gives
\begin{equation}\label{eq:momentaction}
\begin{aligned}
\cL_{\rm mom}\mathsf r(f)&=\mathsf r(A^Tf),\\
\cL_{\rm mom}S(f,g)&=S(A^Tf,g)+S(f,A^Tg)\\
&\quad+f^TDg\,I.
\end{aligned}
\end{equation}
The outputs preserve $\mathscr D_{\rm pol}$ because $A^TE\subset E$. The bounded linear jump coefficients have scalar commutators, whose convergent Gram is exactly $G$. Therefore these data meet every hypothesis of Theorem~\ref{thm:sharp}.
\end{proof}
We do not claim point-norm continuity even on the full $\ell^2$ Weyl algebra: distinct Weyl arguments need not be norm close. Separately, the algebra generated only by finitely supported Weyl arguments need not be preserved, since $X_t^Tf$ has tails. Nor do we assert that this weak moment action proves (H2) for arbitrary nonlinear competitors. Finite-mode invariant-state theory~\cite{arxiv241210020} is not used as an infinite-volume domain reference.

Uniqueness among all states of the full CCR algebra would be false. The nonregular canonical trace $\tau(\mathcal W(f))=\mathbf1_{\{0\}}(f)$ is a state: after combining equal arguments in a finite Weyl sum, $\tau(a^*a)$ is the sum of squared coefficients. Since $X_t$ is invertible,~\eqref{eq:weyl} also preserves $\tau$. This does not conflict with finite-volume uniqueness among normal states in the Schr\"odinger representation.

For $W=F^2$, a simpler exact family is
\begin{equation}\label{eq:squarebath}
J_-=e^{\beta F/4}(p-iFq),\qquad J_+=e^{-\beta F/4}(p+iFq).
\end{equation}
It has $\Gamma=2F\sinh(\beta F/2)$ and $D_{qq}=2\cosh(\beta F/2)$, with $D_{pp}=F^2D_{qq}$. Its modified-Bessel coefficients have exponent one, as required for $d=2$. At zero temperature the same target Hamiltonian has the familiar diameter-two ground-state nullifiers $p_j-i(Fq)_j$. This is not a positive-temperature exception.

\paragraph{Damping is not uniform mixing.}
The lower bound~\eqref{eq:floor} controls first moments. Gaussian-QMS normal invariant states~\cite{arxiv241210020}, weighted-$L^2$ spectral gaps~\cite{arxiv240504947}, and trace-class spectra~\cite{arxiv260906957} require distinct hypotheses and norms. In particular, Fagnola and Li's trace-class analysis warns against reading an energy-independent trace-norm mixing gap from the finite drift matrix. No such mixing theorem is claimed here, even for the constructed baths.

\section{Finite-range stationary states}\label{sec:approx}
For trace-norm comparisons, work on a finite $N$-site ring. For the ordinary chain replace $C,T$ by their degree-$s$ sums $C_s,T_s$ in~\eqref{eq:CT}, keeping the jump formula~\eqref{eq:exactjumps}. Each jump has interval diameter at most $R=2s+2$. Complete positivity is exact at every $s\ge0$, and
\begin{equation}\label{eq:trunc}
\begin{aligned}
\Gamma_s(w)&=2wC_s(w)T_s(w)\ge\beta w/2,\\
g_s(w)&=\frac{C_s(w)^2+wT_s(w)^2}{4wC_s(w)T_s(w)},\\
V_s(k)&=g_s(w(k))\diag(1,w(k)).
\end{aligned}
\end{equation}
The corresponding Gaussian states $\sigma_s$ are the actual unique normal invariant states of these finite-mode baths. With $r_s=C_s/(\sqrt w T_s)>0$, the symplectic eigenvalue is $(r_s+r_s^{-1})/4\ge1/2$. Isolated equality gives a pure stationary mode, not a CP failure.

Put $u_+=\beta\sqrt{w_+}/4$ and
\begin{equation}\label{eq:rem}
B_s=\cosh(u_+)\frac{u_+^{2s+2}}{(2s+2)!},\qquad
\epsilon_s=\frac{B_s}{1-B_s}.
\end{equation}
For $B_s<1$, relative Taylor remainder bounds give
\begin{equation}\label{eq:covbound}
\sup_{w\in[w_-,w_+]}|g_s(w)/g_\beta(w)-1|\le\epsilon_s.
\end{equation}
If $B_s\ge1$, this bound is unavailable but the bath remains physical and stable.

Both states commute in the physical normal-mode number basis. Let $n_s(k)=\sqrt{w(k)}g_s(w(k))-1/2$ and $n_\beta(k)=(e^{\beta\sqrt{w(k)}}-1)^{-1}$. Their exact relative entropy is
\begin{equation}\label{eq:entropy}
\begin{split}
D(\sigma_s\Vert\rho_\beta)=\sum_k\bigg[&(n_s+1)\log\frac{n_\beta+1}{n_s+1}\\
&+n_s\log\frac{n_s}{n_\beta}\bigg],
\end{split}
\end{equation}
with $0\log0=0$. Thus
\begin{equation}\label{eq:pinsker}
\norm{\sigma_s-\rho_\beta}_1\le\min\{2,\sqrt{2D(\sigma_s\Vert\rho_\beta)}\}.
\end{equation}
We use the \emph{full} trace norm throughout; its maximum for states is two. Under the additional small-error condition
\begin{equation}\label{eq:smallerr}
\epsilon_s\le(e^{\beta\sqrt{w_+}}+1)^{-1},
\end{equation}
Taylor's theorem for the single-mode entropy gives
\begin{equation}\label{eq:stateupper}
\norm{\sigma_s-\rho_\beta}_1\le2\epsilon_s\sqrt N\cosh(\beta\sqrt{w_+}/2).
\end{equation}
Appendix~\ref{app:error} gives the constants. The $\sqrt N$ and low-temperature prefactor cannot be dropped. At fixed temperature and band, a sufficient range for this family is $O(\log(N/\varepsilon)/\log\log(N/\varepsilon))$ as $N/\varepsilon\to\infty$. This is an attainable upper scaling, not an optimized law for all nonlinear samplers. Rescaling all jumps fixes a chosen damping floor without changing the invariant state, but does not bound every coupling resource.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{state_error.pdf}
\caption{Upper bounds on the \emph{full} trace norm for the actual finite-range stationary state, obtained from the exact relative entropy~\eqref{eq:entropy} and Pinsker. Ordinary ring, $N=101$, $\mu=\kappa=1$; $R=2s+2$. Values were independently recomputed with 100-digit arithmetic. They are evaluations of a rigorous formula, not interval-certified decimal endpoints or measured trace norms. Cold, low-degree bounds saturate at two and remain shown.}\label{fig:error}
\end{figure}

For the square target, truncating $e^{\pm tF}$ at degree $s\ge1$ in~\eqref{eq:squarebath} gives another CP family of diameter $2s+2$. If $P_s(x)=\sum_{j=0}^sx^j/j!$, its damping is $f[P_s(tf)^2-P_s(-tf)^2]>0$. At $s=0$ it is zero, so that case is excluded. The invariant covariance and the poor cold low-degree controls are retained in Appendix~\ref{app:error} and the evidence package.

\section{Finite-ring support and witnesses}\label{sec:witness}
Finite rings admit stronger spatial quantifiers than the tail theorem. A jump has diameter $R$ if its support lies in a cyclic interval of $R+1$ sites. Bath patterns may be inhomogeneous, overlapping, nonlinear, and unequal in strength. Finite averaging of moment equations and positive Gram contributions over translations and reflection preserves stationarity, support, and positivity; no averaged dynamics is required.

\begin{proposition}[Sufficient finite-ring exclusions]\label{prop:ring}
For either target~\eqref{eq:targets}, a moment-admissible positive-temperature exactly invariant reservoir with jumps of diameter at most $R$ has zero canonical commutator noise at the sizes in Table~\ref{tab:ring}. Under (LC), every such jump is scalar. In the local column, every term of the total coherent Hamiltonian also has diameter at most $R$. The global column permits arbitrary regular coherent control.
\end{proposition}
\begin{table}[tb]\centering
\caption{Sufficient exclusion thresholds. Their constants are not asserted optimal; smaller sizes are not existence results.}\label{tab:ring}
\begin{tabular}{@{}lll@{}}\toprule
Target & Local coherent terms & Global control\\\midrule
Ordinary $W$ & $N\ge4R+2$ & $N\ge4R+4$\\
Square $F^2$ & $N\ge4R+6$ & $N\ge4R+10$\\\bottomrule
\end{tabular}
\end{table}
For the ordinary target,~\eqref{eq:stieltjes} supplies a sign-definite interpolation identity. The square target uses a finite-zero bound for exponential polynomials. Appendix~\ref{app:ring} proves both. Scalar jumps are allowed. Flat bands, classical covariance, and the square-target ground-state limit evade the relevant finite-temperature interpolation conditions.

A signed observable makes the global-control obstruction useful away from the target. Let $\langle f\rangle_N=N^{-1}\sum_k f(w(k))$ and $h_\beta(x)=4xg_\beta(x)$. For $N\ge4R+4$, there is a unique real polynomial $P$ of degree at most $2R+2$ satisfying
\begin{equation}\label{eq:witnessmom}
\begin{aligned}
\langle Pb\rangle_N&=\langle b\rangle_N &&(\deg b\le R+1),\\
\langle Ph_\beta c\rangle_N&=0 &&(\deg c\le R).
\end{aligned}
\end{equation}
Define
\begin{equation}\label{eq:charge}
\begin{aligned}
Q_P&=N^{-1}(q^TWP(W)q+p^TP(W)p),\\
\eta_W&=N^{-1}\Tr(WD_{qq}+D_{pp}).
\end{aligned}
\end{equation}
There is no factor $1/2$ in $Q_P$. For every moment-admissible range-$R$ bath,
\begin{equation}\label{eq:witness}
\om(\cL Q_P)=\eta_W.
\end{equation}
The drift cancels by the annihilation equations, and the noise reduces to~\eqref{eq:charge} by polynomial reproduction. Coherent control cancels because $Q_P$ commutes with $\rho_\beta$. No bath translation invariance or target stationarity is used in~\eqref{eq:witness}. Because $h_\beta>0$, the filter $P$ must change sign; this is not a universal heating statement for the physical Hamiltonian.

\begin{proposition}[Moment-conditioned state error]\label{prop:state}
Let $\sigma$ be an actual stationary state, with stationarity valid on $Q_P$. If $X=\cL Q_P$ has a self-adjoint realization, or a justified cutoff approximation, and finite second moments in both states, then
\begin{equation}\label{eq:lower}
\eta_W^2\le\norm{\sigma-\rho_\beta}_1
\big(\sqrt{\om(X^2)}+\sqrt{\sigma(X^2)}\big)^2.
\end{equation}
\end{proposition}
If $\eta_W>0$, the moment sum is positive, so division gives the corresponding trace-norm lower bound. If that sum is zero,~\eqref{eq:lower} forces $\eta_W=0$ and gives only $0\le0$; no $0/0$ quotient or positive error floor is asserted.
The proof uses the standard trace/moment inequality
\begin{equation}\label{eq:moment}
\begin{split}
|\tr((\rho-\sigma)X)|\le\sqrt{\norm{\rho-\sigma}_1}\,
\big(\sqrt{\rho(X^2)}+\sqrt{\sigma(X^2)}\big).
\end{split}
\end{equation}
Residual-to-distance reasoning is not new. Sarma et al. give a normalized finite-dimensional residual bound for zeroth-order steady-state populations in a weak-coupling expansion, with fixed bath-rate normalization~\cite[Lemma 1 and Appendix C]{arxiv260201794}; their population norm is the full $\ell^1$ norm. It is not a bound on the exact finite-coupling steady state. Here the unbounded-observable step needs the explicit second moments in~\eqref{eq:moment}, proved using Powers--St\o rmer~\cite{powers1970} and spectral cutoffs in Appendix~\ref{app:moment}.

For local total coherent terms of diameter $R_K$, write $Q_P=N^{-1}\sum_x q_x^{(P)}$ and $X_x=\cL(q_x^{(P)})$. The ordinary density has diameter $S=2R+3$, so $X_x$ is supported in a block $B_x$ of at most $S+2\max(R,R_K)+1$ sites, capped at $N$. In particular $4R+4$ sites suffice if $R_K\le R$. Define
\begin{equation}\label{eq:localdefs}
\begin{aligned}
\bar\varepsilon&=N^{-1}\sum_x\norm{(\rho_\beta)_{B_x}-\sigma_{B_x}}_1,\\
\bar M_\tau&=N^{-1}\sum_x\tau(X_x^2).
\end{aligned}
\end{equation}
Summed stationarity and spatial Cauchy--Schwarz give
\begin{equation}\label{eq:localbound}
\eta_W^2\le\bar\varepsilon
\big(\sqrt{\bar M_{\rho_\beta}}+\sqrt{\bar M_\sigma}\big)^2.
\end{equation}
Division is again valid when $\eta_W>0$; a zero moment sum forces $\eta_W=0$ and gives no positive floor. Individual $\sigma(X_x)$ need not vanish. Global coherent control retains~\eqref{eq:lower}, but does not imply these small observation blocks. For on-site jumps with the physical nearest-neighbor Hamiltonian, one must use $R_K=1$.

The square model has a polynomial in $F$ of degree at most $2R+5$, two free coefficients, and density diameter $2R+7$. Its reproduction degree is $R+2$; the annihilation degree remains $R$. The same conclusions hold at $N\ge4R+10$, with $4R+8$ sites when $R_K\le R$. At fixed $R,\beta$ and band, the selected coefficient norms are bounded in $N$ by convergence of the moment systems. Uniform error floors nevertheless require uniform positive noise and output-moment budgets. Neither a gap nor a mean-energy bound supplies those budgets automatically.

\section{Polynomial resources and local error}\label{sec:resources}
The output moments in~\eqref{eq:localbound} are substantive resources. For a specified polynomial class, they can instead be controlled by coefficients and local number moments. This gives a uniform error floor within that class, without a general existence theorem for polynomial Lindblad expressions. Polynomial number-weight estimates and bosonic Sobolev methods are established tools~\cite[Lemma B.1 and Theorem 3.1]{gondolf2024}; finite number-bandwidth truncation also appears in evolution-error certification~\cite[Sec.~3.1]{etienney2026}. Here they are applied to the signed thermal witness.

Fix the canonical coordinates, polynomial presentations, and the ordinary target. Let jumps have degree at most $\ell\ge1$ and diameter $R$, and self-adjoint coherent terms have degree at most $h\ge1$ and diameter $R_K$. Degree counts noncommuting field letters. Write $\|O\|_{\rm w}$ for the sum of absolute coefficients in the chosen word presentation, not an operator norm. Include constant jump coefficients: deleting them generally changes the coherent drift. For each witness support $A_x$, assume
\begin{equation}\label{eq:resources}
\begin{aligned}
\sum_{e:X_e\cap A_x\ne\varnothing}\|K_e\|_{\rm w}&\le H_0,\\
\sum_{a:X_a\cap A_x\ne\varnothing}\|J_a\|_{\rm w}^2&\le J_0.
\end{aligned}
\end{equation}
Let $c_P$ bound the word coefficient norm of $q_x^{(P)}$. Define
\begin{equation}\label{eq:resourceconstant}
\begin{aligned}
m&=\max(h,2\ell),\qquad C_m=2^{m/2}\sqrt{m!},\\
\mathcal B&=2c_P(hH_0+\ell J_0),\qquad \Lambda=C_m\mathcal B.
\end{aligned}
\end{equation}
Then $X_x=\cL(q_x^{(P)})$ has degree at most $m$, coefficient norm at most $\mathcal B$, and the support $B_x$ from~\eqref{eq:localdefs}. For $\mathsf N_B=\sum_{j\in B}a_j^\dagger a_j$, with $a_j=(q_j+ip_j)/\sqrt2$, put
\begin{equation}\label{eq:numberbudgets}
M_{\tau,p}=\frac1N\sum_x\tau((\mathsf N_{B_x}+1)^p),\qquad
S_p=M_{\rho_\beta,p}+M_{\sigma,p}.
\end{equation}
These moments use the fixed local oscillator coordinates. They are not assumed to be conserved by the bath.

\begin{theorem}[Resource-conditioned error]\label{thm:resources}
For the ordinary target on an $N\ge4R+4$ ring, use the filter~\eqref{eq:witnessmom} and the polynomial class~\eqref{eq:resources}. Assume the target moment identities and an actual stationary state $\sigma$ for which the summed witness identity is justified. Let $\bar\varepsilon$ be the average full trace norm in~\eqref{eq:localdefs}. If $M_{\tau,m}<\infty$ for both states, then
\begin{equation}\label{eq:resourceRN}
\eta_W^2\le\bar\varepsilon\Lambda^2
 \big(\sqrt{M_{\rho_\beta,m}}+\sqrt{M_{\sigma,m}}\big)^2.
\end{equation}
More generally, let $\alpha=m/2$ and $p>\alpha$, with $S_p<\infty$. Interpret output means by the cutoff form limit in Appendix~\ref{app:resources}, and require those means to agree with the supplied moment extension and stationary summed-witness identity. For every integer $L\ge m$,
\begin{equation}\label{eq:resourceLM}
\eta_W\le\Lambda\left[\bar\varepsilon(L+1)^\alpha+
 \frac{2S_p}{(L-m+1)^{p-\alpha}}\right].
\end{equation}
If $\eta_W>0$, then $\Lambda>0$: otherwise every output vanishes by~\eqref{eq:wordweight}, contradicting the summed residual identity. Define
\begin{equation}\label{eq:cutoffchoice}
L_* = m-1+\left\lceil\max\left\{1,
 \left(\frac{4\Lambda S_p}{\eta_W}\right)^{1/(p-\alpha)}\right\}\right\rceil.
\end{equation}
Then
\begin{equation}\label{eq:resourcefloor}
\bar\varepsilon\ge\frac{\eta_W}{2\Lambda(L_*+1)^\alpha}>0.
\end{equation}
\end{theorem}
The proof uses the polynomial degree to control both number weights and the width of number-sector transitions. It is given in Appendix~\ref{app:resources}. No second output moment is required in~\eqref{eq:resourceLM}. For $p=m$, the simpler bound~\eqref{eq:resourceRN} can have better constants. The target moments are explicitly bounded by Wick's rule; the actual stationary-state moments remain assumptions to be established for the chosen bath. Invariance on bounded observables alone does not supply the unbounded stationary identity.

\begin{corollary}[Commuting coherent control]\label{cor:commuting}
If the total $K$ satisfies $[K,Q_P]=0$ in the stated moment sense, replace the local outputs by
\[
Y_x=\sum_a\mathcal D_{J_a}(q_x^{(P)}).
\]
Theorem~\ref{thm:resources} then holds with
\begin{equation}\label{eq:dissresources}
m=2\ell,\qquad \mathcal B=2c_P\ell J_0,\qquad
|B_x|\le\min(N,4R+4).
\end{equation}
In particular this applies to $K=H_W$. No coherent coefficient or range budget enters this version.
\end{corollary}
Indeed, the coherent contributions cancel after summing, so $N^{-1}\sum_xY_x=\cL Q_P$. Individual $Y_x$ need not be stationary. This is a different local decomposition from the full-generator $X_x$ above. It gives four-site observation blocks for on-site jumps with the physical Hamiltonian, whereas the full-generator decomposition requires its nearest-neighbor enlargement. Arbitrary added coherent control cannot be discarded this way.

At fixed range and target band, the witness coefficients are bounded in $N$ by Appendix~\ref{app:ring}. For the ordinary cosine representation, one usable bound is
\[
c_P\le(1+\mu^2+4\kappa)\left(1+\sum_n|c_n|\right).
\]
Thus fixed degree, bounded coefficient-to-noise ratios, and bounded local number moments give a size-independent local error floor. Uniform speed-up, $K\mapsto\lambda K$ and $J_a\mapsto\sqrt\lambda J_a$, scales $\eta_W$ and $\Lambda$ equally and leaves both floors unchanged. These resources are presentation-specific; no optimization over jump gauges or canonical coordinates is claimed. Witness conditioning can make the constants poor, and a bound exceeding two would make the asserted resource class empty, not enlarge the range of trace norm.

Existing dissipative regularization results can supply moment budgets for their specified loss models~\cite{lemm2026,rico2026}; applying them requires checking their Hamiltonian, rate, and domain hypotheses. Neither those results nor the present corollary make moments automatic for arbitrary nonlinear competitors. The unrestricted stationary-state error problem and optimal accuracy-versus-range scaling remain open.

\section{Disorder and on-site exceptions}\label{sec:disorder}
For any finite real symmetric $W>0$, define $v(x)=xg_\beta(x)$ and the Hermitian matrix
\begin{equation}\label{eq:cert}
\mathcal C_P(W)=\begin{pmatrix}
WP(W)&-2iP(W)v(W)\\2iP(W)v(W)&P(W)
\end{pmatrix}.
\end{equation}
The target identities give a local Gram pairing
\begin{equation}\label{eq:pairing}
N\om(\cL Q_P)=\sum_J\Tr(\mathcal C_P(W)_{X_J}G_J).
\end{equation}
Appendix~\ref{app:disorder} supplies the algebra and a noncommuting perturbation estimate. If every allowed support obeys $\mathcal C_P(W)_X\succeq mI$ with $m>0$, then
\begin{equation}\label{eq:margin}
\om(\cL Q_P)\ge m\eta_G,\qquad\eta_G=N^{-1}\Tr G.
\end{equation}
This sufficient certificate excludes exact stationarity for nonzero noise, even with global regular coherent control. Failure of a chosen certificate is not a bath construction.

For the ordinary reference $W_0$, the exact witness equations imply
\begin{equation}\label{eq:refmargin}
\mathcal C_{P_N}(W_0)_X=\diag((W_0)_X,I_X).
\end{equation}
The reference margin is at least $m_0=\min(\mu^2,1)$. Keeping $P_N$ fixed, polynomial telescoping and the resolvent identity give
\begin{equation}\label{eq:pertmargin}
\mathcal C_{P_N}(W_0+E)_X\succeq(m_0-L_C\norm{E})I
\end{equation}
for positive $W_0+E$, with explicit $L_C$ in Appendix~\ref{app:disorder}. No commutation between $E$ and $W_0$ is assumed. Dense perturbations are allowed for the finite-system exclusion. Target locality must be reinstated for the local-marginal statement. A radius independent of $N$ exists at fixed $R,\beta,\mu,\kappa$ by bounded witness coefficients; the finite table does not compute that all-size minimum.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{disorder_radii.pdf}
\caption{Conservative interval-certified operator-norm balls for the ordinary reference, $N=17$, $\beta=\mu=\kappa=1$. Every listed ball has local Gram margin at least $0.9$. The radii $10^{-6},10^{-12},10^{-18},10^{-25}$ are sufficient, not maximal tolerances. They are not combined with larger single-pattern certificates. Severe witness conditioning limits their practical scale.}\label{fig:disorder}
\end{figure}
The square witness is polynomial in $F$, not necessarily in $W$. Replacing it by $P(\sqrt W)$ requires additional operator-function estimates and changes locality. The same finite-range disorder corollary is not asserted for that target.

\paragraph{A connected on-site exception.}
The exclusion cannot be extended to arbitrary disordered coupled targets. Suppose $W=U\diag(\lambda_l)U^T$ has distinct eigenvalues and the matrix $\mathcal T_{li}=U_{il}^2$ is invertible. Fix $\gamma>0$ and on-site $q$ diffusions $d_q>0$, and set
\begin{equation}\label{eq:escape}
\begin{aligned}
d_p&=\mathcal T^{-1}\big[4\gamma(\lambda_lg_l)_l-\diag(\lambda_l)\mathcal T d_q\big],\\
G_i&=\begin{pmatrix}d_{qi}&i\gamma\\-i\gamma&d_{pi}\end{pmatrix},\qquad g_l=g_\beta(\lambda_l).
\end{aligned}
\end{equation}
When all $G_i\succeq0$, their factors produce physical on-site linear jumps with dissipative drift $-\gamma I$. A generally dense quadratic coherent correction solves the remaining covariance equations. This is an application of established Gaussian stabilizability methods~\cite{arxiv180401315,arxiv221212245}, not a new general inverse-design principle.

For $N=9$, $\beta=\gamma=1$, choose
\begin{equation}\label{eq:example}
\begin{aligned}
v_i&=1+\tfrac38(7i\bmod9),\\
W&=\diag(v_i)+\kappa(2I-\mathsf S-\mathsf S^{-1}),\quad\kappa=0.01.
\end{aligned}
\end{equation}
An analytic small-coupling bound with outward interval evaluation certifies local Gram eigenvalues above $0.01$ and first-moment decay above $0.1$. The actual high-precision local Gram minimum is about $0.236060$, with a non-nearest coherent entry about $3.20\times10^{-4}$. In this finite system, positive diffusion and a Hurwitz drift identify the Gibbs state as the unique normal invariant state. The target is Gibbs for $H_W$, not for the corrected coherent Hamiltonian. Appendix~\ref{app:escape} gives the reconstruction and its domain of validity.

At $\kappa=1$, the same prescription has a tiny formal stationarity residual but a negative local Gram eigenvalue, about $-0.611$. It is not a Lindblad bath. This failed control distinguishes solving a Lyapunov equation from constructing a physical generator. The valid example gives no local-coherent-control escape and no uniform thermodynamic resource estimate.

\section{Evidence and limits}\label{sec:evidence}
The analytic arguments, finite-dimensional identities, high-precision diagnostics, and interval certificates have different roles. The converse is an analytic theorem for the explicitly bounded moment data. Its application to nonlinear dynamics is conditional on (H1)--(H4), and the separate linear realization does not discharge those hypotheses for other reservoirs. Symbolic Gram and determinant checks, independent reconstruction of linear baths, and finite-ring moment solves test formulas and conventions but do not certify general unbounded generators.

Figure~\ref{fig:error} uses a fresh 100-digit evaluation of the exact normal-mode entropy. Figure~\ref{fig:disorder} uses interval enclosures of the witness coefficients and an analytic matrix perturbation bound. Direct selected-pattern certificates additionally use exact Bernoulli coefficients, an explicit thermal remainder, and interval Gershgorin bounds. Their phase transformation is complex unitary, not real orthogonal.

At $\mu=\kappa=1$, the exact reference identity~\eqref{eq:refmargin} has minimum margin one. Retained float64 exploration reported approximately $0.8269$ at $R=2$, and a later replay gave $0.8332$. These inconsistent values are cancellation and conditioning failures. Neither supports the theorem, the radius table, or a fitted curve. High precision alone is also not an interval proof. Appendix~\ref{app:reproduce} identifies the reproducible evidence and its limits.

Ten scoped Lean modules verify forty finite algebraic, combinatorial, and scalar statements: the modal determinant and ratio identities, a number-product majorant, finite-sum aggregation, floor inversion, common-rate cancellation, and summed coherent-control algebra. Their fresh project rebuild and axiom audit are supplied with exact source hashes. These checks do not formalize the CCR representation, trace/moment inequality, weighted interpolation or cutoff limits, witness existence, thermal-pole converse, Gaussian realization, or unbounded generator domains. The resource theorem uses those separately stated analytic bridges; the module count is not verification of the whole theorem. The bounded moment-data scope and the separate weak-moment realization do not establish a broader nonlinear unbounded-generator class. Arbitrary aperiodic baths, ancillary nonlinear constructions, interacting targets, optimal finite-range error laws, and energy-independent trace-norm mixing remain outside the claims. Exact stationarity with factorial tails is compatible with highly accurate finite-support approximation; the two results have different quantifiers.

\section*{Research contributions and availability}
This research was developed within the AI-assisted AbPh workflow directed by Mark Gladden at EQP AI. OpenAI models contributed substantively to derivations, proof drafts, code, literature comparison, criticism, and manuscript preparation. The retained scientific record and computational checks are internal AI-assisted work, not external human peer review. No independent human mathematical validation or publication acceptance is represented.

The accompanying private review package contains editable LaTeX, vector figures and their code, source data, the unchanged native Original and DRE1--DRE3 archives, versioned comparison manuscripts, scoped Lean sources and build evidence, and a claim-to-evidence map. The source lineage and its numerical failures remain distinguishable from new manuscript checks. No public repository or deposition is claimed. Citation of prior work implies neither participation nor endorsement.

\appendix
\section{Finite-ring interpolation and witness existence}\label{app:ring}
Translation and reflection averaging of the necessary moment equations and Gram blocks preserves the target identities, the support diameter, and total nonnegative on-site noise. The resulting data need not be realized by an averaged nonlinear semigroup. A real even bandwidth-$R$ scalar symbol is a polynomial of degree at most $R$ in $w=\mu^2+2\kappa(1-\cos k)$. There are $\lfloor N/2\rfloor+1$ distinct positive spectral nodes.

\subsection{The Stieltjes identity}
For distinct nodes $x_1,\ldots,x_L>0$, put $v(x)=\prod_i(x-x_i)$. If $\deg F\le L-1$, partial fractions give
\begin{equation}\label{eq:interp}
\sum_i\frac{F(x_i)}{(x_i+s)v'(x_i)}=-\frac{F(-s)}{v(-s)}.
\end{equation}
Also $\sum_i F(x_i)/v'(x_i)=0$ if $\deg F\le L-2$. In the Stieltjes representation~\eqref{eq:stieltjes}, write
\begin{equation}
d\nu(s)=\beta^{-1}\delta_0+\frac2\beta\sum_{n\ge1}\delta_{s_n}.
\end{equation}
For local coherent terms the diagonal stationarity equations are $a(x_i)g_\beta(x_i)+b(x_i)=0$ and $x_ic(x_i)g_\beta(x_i)+e(x_i)=0$, with all polynomial degrees at most $R$. Take $L=2R+2$, multiply by $x_i^j/v'(x_i)$ for $0\le j\le R$, and combine with the coefficients of $a$ or $c$. Equation~\eqref{eq:interp} yields, respectively,
\begin{equation}
\int\frac{a(-s)^2}{v(-s)}\,d\nu(s)=0,\qquad
\int\frac{s c(-s)^2}{v(-s)}\,d\nu(s)=0.
\end{equation}
The denominator has fixed positive sign. Infinitely many atoms at positive $s$ force $a=c=0$, and then $b=e=0$. All sums converge: even the slowest possible integrand is $O(s^{-1})$ and $s_n$ grows quadratically. No divergent total mass is integrated in isolation.

With global coherent control, the target-weighted trace removes its projected Hamiltonian drift. The remaining equation has the form $xc(x)g_\beta(x)+b(x)=0$, where $\deg c\le R$ and $\deg b\le R+1$. Now $L=2R+3$ gives the second integral above with a fixed negative denominator. Thus $c=b=0$. In this case $b=wD_{qq}+D_{pp}$, so positive $w$ and positive Gram diagonals imply zero noise. The averaged zero noise implies zero noise for each original jump. Target faithfulness and the stated local commutant hypothesis make those jumps scalar. These node counts give the two ordinary-chain thresholds in Table~\ref{tab:ring}.

\subsection{The square-dispersion thresholds}
Use $x=f(k)>0$. For range-$R$ coherent terms, the two diagonal equations, after multiplication by $e^{\beta x}-1$, have the form $U(x)e^{\beta x}+V(x)=0$ with $\deg U,\deg V\le R+1$. A nonzero such exponential polynomial of degree bound $t$ has at most $2t+1$ distinct real zeros. Indeed, multiplication by $e^{-\beta x}$ followed by $t+1$ derivatives and Rolle's theorem would otherwise give at least $t+1$ zeros of $e^{-\beta x}(\partial_x-\beta)^{t+1}V(x)$. Its polynomial factor has degree at most $t$. If it vanishes identically, invertibility of $\partial_x-\beta$ on polynomials gives $V=0$ and then $U=0$.

Thus $2R+4$ distinct nodes suffice in the local case. With global coherent control, the weighted trace has polynomial degrees $\deg c\le R$ and $\deg b\le R+2$ in $xc(x)\coth(\beta x/2)/2+b(x)=0$. The degree bound becomes $t=R+2$, requiring $2R+6$ nodes. This proves the square thresholds in Table~\ref{tab:ring}, again giving zero original commutator noise by positivity, with scalarity only under (LC).

\subsection{Existence of the signed moment filter}
For the ordinary chain, let $L=2R+3$ and consider the $L$ functions
\begin{equation}
1,x,\ldots,x^{R+1},\quad h_\beta,xh_\beta,\ldots,x^Rh_\beta.
\end{equation}
A nonzero combination $f=b-h_\beta c$ cannot vanish at $L$ positive nodes. Otherwise multiply by $c(x_i)/v'(x_i)$ and use~\eqref{eq:interp} with $F(x)=xc(x)^2$. The polynomial-only term cancels and the result is a constant multiple of
\begin{equation}
\int\frac{s c(-s)^2}{v(-s)}\,d\nu(s)=0.
\end{equation}
Its fixed sign and infinitely many positive atoms imply $c=b=0$, a contradiction. The integrand here is $O(s^{-2})$ or smaller.

Pair these functions with the polynomials of degree at most $L-1$ in the positive empirical spectral measure. A singular pairing would produce a nonzero $f$ orthogonal to all those polynomials. Its values on the ordered support have at most $L-1$ sign changes. A polynomial with a root between consecutive nonzero values precisely where their sign changes, and overall sign chosen to agree with $f$, has degree at most $L-1$ and strictly positive inner product with $f$. This is a contradiction. A function zero at every support point is already excluded by the zero count. The pairing matrix is invertible, proving the existence and uniqueness in~\eqref{eq:witnessmom}.

The square construction uses $h_\beta^{\rm sq}(x)=2x\coth(\beta x/2)$, reproduction degree $R+2$, and annihilation degree $R$. A nonzero $b-h_\beta^{\rm sq}c$ has at most $2R+5$ zeros by the preceding exponential-polynomial argument. Pairing its $2R+4$ independent basis functions with all polynomials through degree $2R+5$ therefore has full rank. The transpose moment map is surjective and has a two-dimensional kernel. This proves existence but not uniqueness of the square filter. Minimum Euclidean cosine-coefficient norm is the retained numerical selection convention.

For the ordinary chain an economical implementation is
\begin{equation}
P(w(k))=1+\sum_{n=R+2}^{2R+2}c_n\cos(nk),
\end{equation}
followed by $R+1$ annihilation equations against $\cos(ik)$, $0\le i\le R$. For the square target the sum runs from $R+3$ to $2R+5$. Discrete orthogonality automatically gives reproduction, including the Nyquist endpoint. At fixed degree, temperature, and band, the moment matrices converge to their continuous-band versions. The same sign argument makes the limiting matrices full rank. Their inverse or selected right inverse is bounded, and the finitely many remaining admissible $N$ have finite coefficients. This proves the stated size-uniform existence claim, not a practical uniform conditioning estimate.

\section{Stationary-state upper bounds}\label{app:error}
Write $u=\beta\sqrt w/4$. The relative underestimation of $C=\cosh u$ by $C_s$ is at most $B_s$ from~\eqref{eq:rem}. The relative underestimation of $T=\sinh(u)/\sqrt w$ is at most $\cosh(u_+)u_+^{2s+2}/(2s+3)!\le B_s$, using $\sinh u\ge u$. Therefore, when $B_s<1$,
\begin{equation}
\frac{r_s}{r}\in[1-B_s,(1-B_s)^{-1}],\qquad r=\coth u.
\end{equation}
Since $r+r^{-1}$ is a sum of positive terms, the same interval contains $g_s/g_\beta$. This proves~\eqref{eq:covbound} without relying on a grid over the band.

For a thermal mode with mean occupation $n$, its geometric number distribution has entropy $(n+1)\log(n+1)-n\log n$. Subtracting the target log probability gives~\eqref{eq:entropy}; the sum over all $N$ real normal modes retains degeneracies. The second derivative with respect to the trial occupation is $[n(n+1)]^{-1}$. Under~\eqref{eq:smallerr},
\begin{equation}
|n_s-n_\beta|\le\epsilon_s(n_\beta+1/2)\le n_\beta/2.
\end{equation}
Along this segment the second derivative is at most $4/[n_\beta(n_\beta+1)]$. Taylor's theorem and
\begin{equation}
\frac{(n_\beta+1/2)^2}{n_\beta(n_\beta+1)}=\cosh^2(\beta\sqrt w/2)
\end{equation}
give $D\le2\epsilon_s^2\sum_k\cosh^2(\beta\sqrt{w(k)}/2)$. Pinsker gives~\eqref{eq:stateupper}. This derivation requires the displayed small-error condition; the exact entropy remains valid outside it.

For the square target put $A_s=P_s(tf)$ and $B_s^-=P_s(-tf)$. The invariant $qq$ covariance is
\begin{equation}
g_s^{\rm sq}(f)=\frac{A_s^2+(B_s^-)^2}{2f[A_s^2-(B_s^-)^2]}.
\end{equation}
The $pp$ covariance is $f^2g_s^{\rm sq}$. For $s\ge1$ the sum defining $A_s$ contains positive even and odd terms, so $|B_s^-|<A_s$ and the damping is positive. At $s=0$ it vanishes. These formulas yield the actual stationary state and the same entropy comparison with occupation $fg_s^{\rm sq}-1/2$. They do not transfer the ordinary-chain remainder constants to the square target.

\section{Moment and marginal bounds}\label{app:moment}
For bounded self-adjoint $X$, put $B=\sqrt\rho-\sqrt\sigma$. The identity $\rho-\sigma=\sqrt\rho B+B\sqrt\sigma$ and Hilbert--Schmidt Cauchy--Schwarz give
\begin{equation}
|\tr((\rho-\sigma)X)|\le\norm B_2\big(\norm{X\sqrt\rho}_2+\norm{\sqrt\sigma X}_2\big).
\end{equation}
The Powers--St\o rmer inequality~\cite{powers1970} $\norm B_2^2\le\norm{\rho-\sigma}_1$ proves~\eqref{eq:moment}. A short proof records the ingredient independently of citation access. Set $S=\sqrt\rho$, $T=\sqrt\sigma$, $R=S-T$, and $Q=S+T$. Then $Q\succeq\pm R$. In an eigenbasis of compact self-adjoint $R$, $\langle e_n,Qe_n\rangle\ge|r_n|$. Trace duality therefore gives
\begin{equation}
\begin{split}
\norm R_2^2&\le\Tr(|R|Q)\\
&=\Tr\big[\operatorname{sgn}(R)(S^2-T^2)\big]\\
&\le\norm{S^2-T^2}_1.
\end{split}
\end{equation}
The products are trace class by Hilbert--Schmidt Cauchy--Schwarz. For an unbounded self-adjoint $X$, apply this result to $X\mathbf1_{[-M,M]}(X)$ and pass to the limit with the assumed second moments. This proof does not use the generally false operator order inequality $|\rho-\sigma|\le\rho+\sigma$.

To specify the density support, let $a_r,b_r$ be the coefficients of the formal even Laurent polynomials $WP$ and $P$. Before identifying the ring shift power $\mathsf S^N$ with $I$, use
\begin{equation}
q_x^{(P)}=a_0q_x^2+b_0p_x^2+2\sum_{r=1}^{S}(a_rq_xq_{x+r}+b_rp_xp_{x+r}).
\end{equation}
This forward-bond expression has diameter $S=2R+3$ in the ordinary case and $2R+7$ in the square case. At a Nyquist displacement, using already folded Fourier coefficients in the doubled term would incorrectly double its contribution. Every generator term disjoint from this support acts trivially, so the generator output is supported on diameter $S+2\max(R,R_K)$, or the full ring when appropriate.

Stationarity after summing these outputs gives $\eta_W=N^{-1}\sum_x\tr[((\rho_\beta)_{B_x}-\sigma_{B_x})X_x]$. Apply~\eqref{eq:moment} on each block and Cauchy--Schwarz to each of the two spatial sums. The result is~\eqref{eq:localbound}. A fixed resource class with $\eta_W\ge\eta_0>0$ and $\bar M_\tau\le M_0$ for both states, where $M_0>0$, has floor $\eta_0^2/(4M_0)$. Whether those budgets hold must be proved separately for that class.

Bounded mean energy alone does not control the necessary higher moments. The state $(1-L^{-1})|0\rangle\langle0|+L^{-1}|L\rangle\langle L|$ has full trace distance $2/L$ from vacuum and mean occupation one, but second occupation moment $L$. No unconditional nonlinear stationary-state error lower bound follows from a target covariance residual.

\section{Polynomial resources and number cutoffs}\label{app:resources}
\subsection{Coefficient and number-weight estimates}
For a word $w$ of length $d$ and a quadratic word $uv$, the product commutator identity gives at most $2d$ scalar canonical contractions in $[w,uv]$. Each has modulus at most one and output length at most $d$. Adjunction preserves the word coefficient norm, and concatenation is submultiplicative. Since
\[
\mathcal D_J(Q)=\tfrac12\{J^\dagger[Q,J]+[J^\dagger,Q]J\},
\]
coherent and dissipative terms contribute at most $2hc_P\|K_e\|_{\rm w}$ and $2\ell c_P\|J_a\|_{\rm w}^2$, respectively. This proves~\eqref{eq:resourceconstant}. Locally summable countable families converge in the finite-dimensional space of words on $B_x$ of degree at most $m$; this statement does not generate a semigroup. All identity coefficients of jumps are included. For $J=L+cI$, removing $cI$ requires the coherent correction $(i/2)(\bar cL-cL^\dagger)$ and a new budget calculation.

Put $A=\mathsf N_B+1$. On the $n$-particle sector, a ladder word of length $d$ has norm at most $\sqrt{(n+1)\cdots(n+d)}$. It has one fixed number shift, so different input number sectors have orthogonal outputs. The scalar inequality $n+j\le j(n+1)$ gives
\[
\|w\psi\|\le\sqrt{d!}\,\|A^{d/2}\psi\|.
\]
Expanding a canonical $q,p$ word into ladder words costs at most $2^{d/2}$ in coefficient sum. Triangle inequality, $A\ge I$, and monotonicity in $d$ then give, for every output polynomial,
\begin{equation}\label{eq:wordweight}
\|X\psi\|\le\Lambda\|A^{m/2}\psi\|
\end{equation}
on finite-particle vectors and by weighted-domain extension. A whole polynomial need not have a single number shift; the triangle inequality is essential.

Let $P_L=\mathbf1_{\{\mathsf N_B\le L\}}$ and $X_L=P_LXP_L$. Symmetry of the output polynomial makes $X_L$ bounded self-adjoint. No assertion of essential self-adjointness of arbitrary symmetric polynomials is needed. The same estimate holds for $X_L$. For $L\ge m$, number bandwidth gives $(X-X_L)P_{L-m}=0$ and hence
\[
\|(X-X_L)\psi\|\le2\Lambda
 \|A^{m/2}\mathbf1_{\{\mathsf N_B>L-m\}}\psi\|.
\]
If $\tau(A^m)<\infty$, summing over the spectral decomposition of $\tau$ proves
\begin{equation}\label{eq:HScutoff}
\begin{split}
\|(X-X_L)\sqrt\tau\|_2^2
 &\le4\Lambda^2\tau(A^m\mathbf1_{\{\mathsf N_B>L-m\}})\to0,\\
\tau(X_L^2)&\le\Lambda^2\tau(A^m).
\end{split}
\end{equation}
The bounded trace/moment inequality~\eqref{eq:moment} therefore passes to the outputs. Apply it on each $B_x$, then use spatial Cauchy--Schwarz and the summed residual identity to obtain~\eqref{eq:resourceRN}.

\subsection{Lower moments through symmetric interpolation}
Set $\alpha=m/2$. On the finite-dimensional range of $P_M$, estimate~\eqref{eq:wordweight} and its adjoint give
\[
\|X_M A_M^{-\alpha}\|\le\Lambda,\qquad
\|A_M^{-\alpha}X_M\|\le\Lambda.
\]
Apply the three-lines theorem to matrix elements of
\[
F_M(z)=A_M^{-\alpha z}X_M A_M^{-\alpha(1-z)}.
\]
On each boundary of $0\le\Re z\le1$ this is a unitary conjugate of one of the two displayed operators. Consequently
\[
\|A_M^{-\alpha/2}X_M A_M^{-\alpha/2}\|\le\Lambda.
\]
Extend these sandwiches by zero. On finite-particle vectors their actions eventually stabilize because the number bandwidth is at most $m$. Uniform boundedness gives a strong limit $T=T^\dagger$, $\|T\|\le\Lambda$. The polynomial form is represented by $X=A^{\alpha/2}TA^{\alpha/2}$. When $\tau(A^\alpha)<\infty$, the operator $Z_\tau=A^{\alpha/2}\sqrt\tau$ is Hilbert--Schmidt, with $\|Z_\tau\|_2^2=\tau(A^\alpha)$. Define the positive trace-class sandwich $\Theta_\tau=Z_\tau Z_\tau^\dagger$ and the form mean
\begin{equation}\label{eq:formmean}
\tau(X)=\Tr(T\Theta_\tau).
\end{equation}
Thus $A^{\alpha/2}\tau A^{\alpha/2}$ means $\Theta_\tau$, without assuming an everywhere-defined product of unbounded operators. Since $A$ and $P_L$ commute, $\tau(X_L)=\Tr(P_LTP_L\Theta_\tau)$. The uniformly bounded strong convergence $P_LTP_L\to T$ proves $\tau(X_L)\to\tau(X)$. It agrees with the polynomial action on its weighted operator domain. For lower moments it is the stated form mean, not an unproved assertion about an arbitrary self-adjoint realization or $\tau(X^2)$. Its agreement with the supplied generator extension and actual stationary identity remains a hypothesis of Theorem~\ref{thm:resources}.

Let $E_L=\mathbf1_{\{\mathsf N_B>L-m\}}$. Number bandwidth and symmetry imply
\[
X-X_L=E_L(X-X_L)E_L
\]
as weighted forms. Its sandwich is $T-P_LTP_L$, with norm at most $2\Lambda$. For $p>\alpha$,
\begin{equation}\label{eq:formtail}
\begin{split}
|\tau(X-X_L)|&\le2\Lambda\tau(A^\alpha E_L)\\
&\le\frac{2\Lambda\tau(A^p)}{(L-m+1)^{p-\alpha}}.
\end{split}
\end{equation}
The denominator is a conservative bound since $A\ge L-m+2$ on $E_L$. The form mean and cutoff convergence already exist at moment order $\alpha$; the strict inequality $p>\alpha$ supplies the uniform vanishing tail. Also $\|X_L\|\le\Lambda(L+1)^\alpha$. Apply trace duality to $X_L$ and~\eqref{eq:formtail} to each state's tail, then average over blocks. This proves~\eqref{eq:resourceLM}. The choice~\eqref{eq:cutoffchoice} makes its tail at most $\eta_W/2$, yielding~\eqref{eq:resourcefloor}. Balancing the two terms gives continuity exponent $1-m/(2p)$; the displayed integer formulas retain the rounding and are the exact statements.

The strict moment threshold cannot be removed from a uniform expectation-continuity result for all polynomials. For $m=2a$, $a\ge1$, take $X=(\mathsf N+1)^a$, $\rho=|0\rangle\langle0|$, and
\[
\sigma_L=(1-(L+1)^{-a})\rho+(L+1)^{-a}|L\rangle\langle L|.
\]
Then the full trace norm tends to zero, both $a$th moments stay below two, but $(\sigma_L-\rho)(X)\to1$. These are not asserted to be stationary states of a common resource-bounded bath. The example limits this continuity argument, not every possible stationary-state theorem with additional dynamical structure.

\subsection{Target moments and coherent cancellation}
Write $v=\|V_\beta\|$, $c=\max(1,v+1/2)$ and let $b$ bound the observation-block size. The ordered two-point contractions of a quasi-free state are entries of $V_\beta+i\Omega/2$. Wick's rule bounds any ordered word of at most $2k$ fields by $(2k-1)!!c^k$. Since
\[
\mathsf N_B+1=(1-|B|/2)I+\tfrac12\sum_{i=1}^{2|B|}\mathsf r_i^2,
\]
its word coefficient norm is at most $1+3b/2$. For any integer $k\ge1$,
\begin{equation}\label{eq:wickresource}
M_{\rho_\beta,k}\le(1+3b/2)^k(2k-1)!!c^k.
\end{equation}
For real $0<p\le k$, scalar spectral-measure H\"older and spatial concavity give $M_{\rho_\beta,p}\le M_{\rho_\beta,k}^{p/k}$. These bounds are independent of total ring size when $b$ and the target band are fixed. They do not assume the reduced thermal state commutes with $\mathsf N_B$.

For Corollary~\ref{cor:commuting}, sum the coherent commutators before localizing the residual. Their sum is $i[K,NQ_P]=0$. Only jumps meeting a witness support remain, giving the dissipative degree, coefficient budget and block size in~\eqref{eq:dissresources}. For $K=H_W$, diagonalize $W$: both $H_W$ and $Q_P$ are linear combinations of the commuting individual mode energies. The argument does not apply to a general Kerr addition or arbitrary global control.

\section{Gram pairing and disorder bounds}\label{app:disorder}
Write $G=D+iB$ with $B$ real antisymmetric and set $A_0=B\Omega$. Equation~\eqref{eq:gram} implies $A-A_0=\Omega T$ for a real symmetric $T$. This algebraic remainder need not equal the physical coherent drift. For $S_P=\diag(WP,P)$ one has $V_\beta S_P=\diag(Pv,Pv)$, which commutes with $\Omega$. Its trace pairing with $\Omega T$ vanishes. Consequently
\begin{equation}
\begin{split}
N\om(\cL Q_P)&=\Tr(S_PD)+2\Tr(\Omega V_\beta S_PB)\\
&=\Tr(\mathcal C_P(W)G),
\end{split}
\end{equation}
and the supported sum of positive Gram matrices gives~\eqref{eq:pairing}. The witness moment equations set the compressed $P$ block to $I$, the compressed $WP$ block to $W_0$, and the compressed $Pv$ block to zero, proving~\eqref{eq:refmargin} exactly.

Let $\norm E\le\delta_0<\mu^2$, $B_* =\norm{W_0}+\delta_0$, and $P(x)=\sum_j a_jx^j$. Noncommutative telescoping gives bounds
\begin{equation}
M=\sum_j|a_j|B_*^j,\qquad L_P=\sum_j j|a_j|B_*^{j-1}
\end{equation}
for $\norm{P(W)}$ and the operator Lipschitz constant between the two matrices. The convergent representation
\begin{equation}
v(W)=\beta^{-1}I+\frac2\beta\sum_{n\ge1}W(W+s_nI)^{-1}
\end{equation}
and the resolvent identity yield
\begin{equation}
\begin{aligned}
\norm{v(W)}&\le\beta^{-1}+\beta B_*/12,\\
\norm{v(W)-v(W_0)}&\le(\beta/12)\norm E.
\end{aligned}
\end{equation}
Here $\sum_{n\ge1}s_n^{-1}=\beta^2/24$. Subtract each pair of summands before taking norms; the resulting $1/s_n$ bound is summable. Splitting off a divergent series of identity matrices is invalid.

One admissible constant in~\eqref{eq:pertmargin} is
\begin{equation}\label{eq:LC}
\begin{split}
L_C={}&\max(M+B_*L_P,L_P)\\
&+2\{L_P(\beta^{-1}+\beta B_*/12)+M\beta/12\}.
\end{split}
\end{equation}
For the numerical ordinary reference, write $Y=(3I-W)/2$ and $P=\sum b_jY^j$. With $\delta_0=1/2$, $\norm Y\le5/4$ and $B_*=11/2$, one may instead take $M=\sum|b_j|(5/4)^j$ and $L_P=\frac12\sum j|b_j|(5/4)^{j-1}$. Interval-enclosed coefficients and~\eqref{eq:LC} give the rounded ball radii in Fig.~\ref{fig:disorder}.

For the separate selected rational matrices at $\beta=1$ and $\norm W<6$, exact Bernoulli coefficients give
\begin{equation}
v(W)=I+\sum_{n=1}^{M_*}\frac{B_{2n}}{(2n)!}W^n+\mathcal R_{M_*},
\end{equation}
with $\norm{\mathcal R_{M_*}}\le\frac{10}{3}(1/6)^{M_*+1}/(1-1/6)$. This follows from $|B_{2n}|/(2n)!=2\zeta(2n)/(2\pi)^{2n}$, $\zeta(2n)\le\pi^2/6$, and $9<\pi^2<10$. The retained certificates use $M_*=130$, interval matrix arithmetic, and a complex unitary phase change on the $p$ block before a real Gershgorin estimate. Subtracting $2\norm{P(W)}\norm{\mathcal R_{M_*}}$ accounts for the analytic tail. These selected-pattern certificates are distinct from operator-norm balls.

\section{An exact on-site bath}\label{app:escape}
Factor each positive matrix $G_i=B_i^\dagger B_i$. The coefficient rows $\ell=iB_i\Omega_2$ have commutator rows $i\ell\Omega_2=B_i$ and hence give the prescribed Gram matrix. Strict positivity is $d_{qi}>0$ and $d_{qi}d_{pi}>\gamma^2$.

In normal coordinates set $y_l=\lambda_lg_l$ and
\begin{equation}
\begin{aligned}
R_q&=U^T\diag(d_q)U-2\gamma\diag(g),\\
R_p&=U^T\diag(d_p)U-2\gamma\diag(y).
\end{aligned}
\end{equation}
Equation~\eqref{eq:escape} says $(R_p)_{ll}+\lambda_l(R_q)_{ll}=0$. Define $C_{ll}=-(R_q)_{ll}/(2g_l)$ and, for $l<m$, set $\Delta_{lm}=g_my_m-g_ly_l$ and
\begin{equation}
\begin{aligned}
C_{lm}&=[-(R_q)_{lm}y_m-g_l(R_p)_{lm}]/\Delta_{lm},\\
C_{ml}&=[g_m(R_p)_{lm}+y_l(R_q)_{lm}]/\Delta_{lm}.
\end{aligned}
\end{equation}
The denominators are nonzero because $g_ly_l=\frac14\coth^2(\beta\sqrt{\lambda_l}/2)$ strictly decreases with $\lambda_l$. With $C$ returned to site coordinates, the correction Hessian
\begin{equation}
K_c=\begin{pmatrix}0&C^T\\C&0\end{pmatrix}
\end{equation}
gives drift $\diag(C,-C^T)$. Its two diagonal covariance equations are solved by the preceding formulas. Adding the physical Hamiltonian gives $A=-\gamma I+\Omega[\diag(W,I)+K_c]$ and $AV+VA^T+D=0$. For $M=V^{-1/2}AV^{1/2}$, the symmetric part obeys
\begin{equation}
\tfrac12(M+M^T)=-\tfrac12V^{-1/2}DV^{-1/2}<0.
\end{equation}
Thus $A$ is Hurwitz. For every normal finite-mode input state, its evolved Weyl characteristic function tends to that of the Gaussian target. The target is therefore the unique normal invariant state. This argument neither covers nonregular CCR states nor gives an energy-independent trace-norm mixing bound.

At zero coupling choose $d_{qi}=2\gamma g_\beta(a_i)$ for distinct positive diagonal entries $a_i$. Then $d_{pi}=2\gamma a_ig_\beta(a_i)$ and
\begin{equation}
d_{qi}d_{pi}-\gamma^2=\gamma^2\operatorname{csch}^2(\beta\sqrt{a_i}/2)>0.
\end{equation}
At fixed finite $N$ this remains positive for sufficiently small coupling. For~\eqref{eq:example}, take $a_i=v_i+2\kappa$, separation $\Delta=3/8$, and off-diagonal norm $e\le2\kappa$. Weyl's bound and the eigenvector equation give
\begin{equation}
\norm{\mathcal T-I}_\infty\le h:=2[e/(\Delta-e)]^2<1.
\end{equation}
The complement estimate uses the diagonal matrix minus the matched eigenvalue, with the entire perturbation on the right; it does not assume separation from an unknown perturbed complementary spectrum. Set $a_-=1+2\kappa$, $a_+=4+2\kappa$, $B=a_++e$, $q_{\max}=2\gamma g(a_-)$, and $p_{\max}=2\gamma v(a_+)$. Then
\begin{equation}
\begin{gathered}
\norm{d_p-2\gamma v(a)}_\infty\le E_p,\\
E_p:=\frac{\gamma\beta e/3+e q_{\max}+Bhq_{\max}+hp_{\max}}{1-h}.
\end{gathered}
\end{equation}
The determinant margin is at least $\gamma^2\operatorname{csch}^2(\beta\sqrt{a_+}/2)-q_{\max}E_p$. The retained outward interval certificate gives $h<0.00635$, $E_p<0.122$, and determinant margin $>0.462$. Dividing by a trace upper bound and using the Lyapunov decay estimate yields conservative exported eigenvalue and damping floors $0.01$ and $0.1$. High-precision eigenvectors are diagnostics, not premises of this certificate.

\section{Evidence and reproduction}\label{app:reproduce}
The unchanged Original and DRE1--DRE3 native archives, extracted science, audit ledgers, and version-specific prior-art comparisons accompany this manuscript. Original supplies the Gram identity and finite-ring exclusions; DRE1 the factorial converse, attaining bath, and approximate invariant states; DRE2 the signed filters and conditional errors; DRE3 the disorder certificates and on-site countercontrol. The claim map separates these antecedents from the stage 5 bounded-data formulation, UCP tensor construction, thermal-GNS continuity, weak moments, and self-contained Powers--St\o rmer proof, and from the later explicit polynomial domain, Gaussian positive-kernel step, and nonregular-state caveat. None establishes a general nonlinear generator-domain theorem.

The figure code recomputes the ordinary $N=101$ entropy at 100 digits, checks the retained CSV, evaluates scalar thermal-root counts, and plots only the $N=17$, $\beta=1$ certified disorder balls. Its report separates diagnostics from inherited intervals. The retained records include float64 cancellation failures and the non-CP $\kappa=1$ formal bath.

The package's evidence navigation file maps historical paths to retained replay logs, results, source trees, and native archives. Historical checks are not relabeled as newly rerun. Native scripts should be run on scratch copies; the light manuscript build does not repeat those campaigns. Current QA binds editable-source, figure, PDF, and inspected-render hashes. The independent AI-assisted research criticism and publication refinements are recorded separately. The new resource corollaries and their analytic bridges are distinguished from the inherited science and the finite Lean kernels. No independent human validation, publication acceptance, or Lean verification of the analytic results or domains is claimed.

\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{29}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Toscano and Nicacio(2022)]{arxiv220705151}
Fabricio Toscano and Fernando Nicacio.
\newblock Thermal equilibrium in {Gaussian} dynamical semigroups.
\newblock \href{https://arxiv.org/pdf/2207.05151v3}{\mbox{arXiv:2207.05151v3}},
  2022.

\bibitem[Nicacio and Koide(2024)]{arxiv240610477}
F.~Nicacio and T.~Koide.
\newblock Complete positivity and thermal relaxation in quadratic quantum
  master equations.
\newblock \href{https://arxiv.org/pdf/2406.10477v2}{\mbox{arXiv:2406.10477v2}},
  2024.

\bibitem[Lampo et~al.(2016)Lampo, Lim, Wehr, Massignan, and
  Lewenstein]{arxiv160406033}
Aniello Lampo, Soon~Hoe Lim, Jan Wehr, Pietro Massignan, and Maciej Lewenstein.
\newblock A {Lindblad} model of quantum brownian motion.
\newblock \href{https://arxiv.org/pdf/1604.06033v2}{\mbox{arXiv:1604.06033v2}},
  2016.

\bibitem[Kraus and Osborne(2012)]{arxiv12063102}
Christina~V. Kraus and Tobias~J. Osborne.
\newblock A time-dependent variational principle for dissipative dynamics.
\newblock \href{https://arxiv.org/pdf/1206.3102v2}{\mbox{arXiv:1206.3102v2}},
  2012.

\bibitem[Cramer et~al.(2008)Cramer, Serafini, and Eisert]{arxiv08030890}
M.~Cramer, A.~Serafini, and J.~Eisert.
\newblock Locality of dynamics in general harmonic quantum systems.
\newblock \href{https://arxiv.org/pdf/0803.0890v2}{\mbox{arXiv:0803.0890v2}},
  2008.

\bibitem[Zhang and Barthel(2022)]{arxiv220405346}
Yikang Zhang and Thomas Barthel.
\newblock Criticality and phase classification for quadratic open quantum
  many-body systems.
\newblock \href{https://arxiv.org/pdf/2204.05346v2}{\mbox{arXiv:2204.05346v2}},
  2022.

\bibitem[Shiraishi et~al.(2025)Shiraishi, Nakagawa, and Mori]{arxiv250710080}
Koki Shiraishi, Masaya Nakagawa, and Takashi Mori.
\newblock Davies equation without the secular approximation: Reconciling
  locality with quantum thermodynamics for open quadratic systems.
\newblock \href{https://arxiv.org/pdf/2507.10080v1}{\mbox{arXiv:2507.10080v1}},
  2025.

\bibitem[Tupkary et~al.(2023)Tupkary, Dhar, Kulkarni, and
  Purkayastha]{arxiv230102146}
Devashish Tupkary, Abhishek Dhar, Manas Kulkarni, and Archak Purkayastha.
\newblock Searching for lindbladians obeying local conservation laws and
  showing thermalization.
\newblock \href{https://arxiv.org/pdf/2301.02146v2}{\mbox{arXiv:2301.02146v2}},
  2023.

\bibitem[Johnson et~al.(2015)Johnson, Ticozzi, and Viola]{arxiv150607756}
Peter~D. Johnson, Francesco Ticozzi, and Lorenza Viola.
\newblock General fixed points of quasi-local frustration-free quantum
  semigroups: from invariance to stabilization.
\newblock \href{https://arxiv.org/pdf/1506.07756v2}{\mbox{arXiv:1506.07756v2}},
  2015.

\bibitem[Chen et~al.(2023)Chen, Kastoryano, and Gilyén]{arxiv231109207}
Chi-Fang Chen, Michael~J. Kastoryano, and András Gilyén.
\newblock An efficient and exact noncommutative quantum {Gibbs} sampler.
\newblock \href{https://arxiv.org/pdf/2311.09207v2}{\mbox{arXiv:2311.09207v2}},
  2023.

\bibitem[Ding et~al.(2024)Ding, Li, and Lin]{arxiv240405998}
Zhiyan Ding, Bowen Li, and Lin Lin.
\newblock Efficient quantum {Gibbs} samplers with kubo--martin--schwinger
  detailed balance condition.
\newblock \href{https://arxiv.org/pdf/2404.05998v5}{\mbox{arXiv:2404.05998v5}},
  2024.

\bibitem[Scandi and Alhambra(2025)]{arxiv250520064}
Matteo Scandi and Álvaro~M. Alhambra.
\newblock Thermalization in open many-body systems and kms detailed balance.
\newblock \href{https://arxiv.org/pdf/2505.20064v2}{\mbox{arXiv:2505.20064v2}},
  2025.

\bibitem[Lurie(2018)]{lurie2018jensen}
Jacob Lurie.
\newblock Lecture 13: Digression---jensen's formula.
\newblock Math 205 lecture notes, Harvard University, 2018.
\newblock URL
  \url{https://people.math.harvard.edu/~lurie/205notes/Lecture13-Jensen.pdf}.
\newblock October 31, pp. 1--2; full text checked 2026-11-07.

\bibitem[Dritschel and Rovnyak(2009)]{dritschel2009}
Michael~A. Dritschel and James Rovnyak.
\newblock The operator {Fej{\'e}r--Riesz} theorem.
\newblock \href{https://arxiv.org/pdf/0903.3639v1}{\mbox{arXiv:0903.3639v1}},
  2009.
\newblock Sec. 1, p. 2; checked 2026-11-07.

\bibitem[Demoen et~al.(1979)Demoen, Vanheuverzwijn, and Verbeure]{demoen1979}
B.~Demoen, P.~Vanheuverzwijn, and A.~Verbeure.
\newblock Completely positive quasi-free maps of the {CCR}-algebra.
\newblock \emph{Reports on Mathematical Physics}, 15:\penalty0 27--39, 1979.
\newblock \doi{10.1016/0034-4877(79)90049-1}.

\bibitem[Hellmich(2010)]{hellmich2010}
M.~Hellmich.
\newblock Quasi-free semigroups on the {CCR} algebra.
\newblock \emph{Reports on Mathematical Physics}, 66:\penalty0 277--298, 2010.
\newblock \doi{10.1016/S0034-4877(10)80031-X}.

\bibitem[Hellmich(2009)]{hellmich2009thesis}
Mario Hellmich.
\newblock \emph{Decoherence in Infinite Quantum Systems}.
\newblock PhD thesis, Universit{\"a}t Bielefeld, January 2009.
\newblock URL \url{https://d-nb.info/993086705/34}.
\newblock Sec. 4.1, Theorem 4.2, pp. 104--105; checked 2026-11-07.

\bibitem[Petz(2011)]{petz2011ccr}
D{\'e}nes Petz.
\newblock The algebra of the canonical commutation relation.
\newblock Author-hosted notes, 2011.
\newblock URL \url{https://math.bme.hu/~petz/CCR.pdf}.
\newblock Dated November 21, 2011; Sec. 3.4, Proposition 3.13, Lemma 3.14 and
  Theorem 3.15, pp. 21--22; checked 2026-11-07.

\bibitem[Girotti and Poletti(2024)]{arxiv241210020}
Federico Girotti and Damiano Poletti.
\newblock Gaussian quantum {Markov} semigroups on finitely many modes admitting
  a normal invariant state.
\newblock \href{https://arxiv.org/pdf/2412.10020v1}{\mbox{arXiv:2412.10020v1}},
  2024.

\bibitem[Fagnola et~al.(2024)Fagnola, Poletti, Sasso, and
  Umanità]{arxiv240504947}
Franco Fagnola, Damiano Poletti, Emanuela Sasso, and Veronica Umanità.
\newblock The spectral gap of a {Gaussian} quantum markovian generator.
\newblock \href{https://arxiv.org/pdf/2405.04947v1}{\mbox{arXiv:2405.04947v1}},
  2024.

\bibitem[Fagnola and Li(2026)]{arxiv260906957}
Franco Fagnola and Zheng Li.
\newblock Trace-class spectra of irreducible {Gaussian} quantum {Markov}
  semigroups.
\newblock \href{https://arxiv.org/pdf/2609.06957v2}{\mbox{arXiv:2609.06957v2}},
  2026.

\bibitem[Sarma et~al.(2026)Sarma, Kulkarni, Purkayastha, and
  Tupkary]{arxiv260201794}
Soumyadeep Sarma, Manas Kulkarni, Archak Purkayastha, and Devashish Tupkary.
\newblock Semidefinite programming for understanding the limitations of
  {Lindblad} equations.
\newblock \href{https://arxiv.org/pdf/2602.01794v2}{\mbox{arXiv:2602.01794v2}},
  2026.

\bibitem[Powers and St{\o}rmer(1970)]{powers1970}
Robert~T. Powers and Erling St{\o}rmer.
\newblock Free states of the canonical anticommutation relations.
\newblock \emph{Communications in Mathematical Physics}, 16:\penalty0 1--33,
  1970.
\newblock \doi{10.1007/BF01645492}.

\bibitem[Gondolf et~al.(2024)Gondolf, M{\"o}bus, and Rouz{\'e}]{gondolf2024}
Paul Gondolf, Tim M{\"o}bus, and Cambyse Rouz{\'e}.
\newblock Energy preserving evolutions over bosonic systems.
\newblock \emph{Quantum}, 8:\penalty0 1551, 2024.
\newblock \doi{10.22331/q-2024-12-04-1551}.
\newblock URL \url{https://arxiv.org/abs/2307.13801v3}.
\newblock Comparison text: arXiv:2307.13801v3.

\bibitem[Etienney et~al.(2026)Etienney, Robin, and Rouchon]{etienney2026}
Paul-Louis Etienney, R{\'e}mi Robin, and Pierre Rouchon.
\newblock A posteriori error estimates for the lindblad master equation.
\newblock \emph{Quantum}, 10:\penalty0 2031, 2026.
\newblock \doi{10.22331/q-2026-03-16-2031}.
\newblock URL \url{https://arxiv.org/abs/2501.09607v6}.
\newblock Comparison text: arXiv:2501.09607v6.

\bibitem[Lemm and M{\"o}bus(2026)]{lemm2026}
Marius Lemm and Tim M{\"o}bus.
\newblock Dissipation-enabled operator-norm locality bounds for {Bose--Hubbard}
  hamiltonians, 2026.
\newblock URL \url{https://arxiv.org/abs/2610.01669v1}.
\newblock arXiv:2610.01669v1.

\bibitem[Rico et~al.(2026)Rico, Gondolf, and M{\"o}bus]{rico2026}
Pablo~Costa Rico, Paul Gondolf, and Tim M{\"o}bus.
\newblock Instantaneous {Sobolev} regularization for dissipative bosonic
  dynamics, 2026.
\newblock URL \url{https://arxiv.org/abs/2512.04066v2}.
\newblock arXiv:2512.04066v2.

\bibitem[Rudnicki and Gneiting(2018)]{arxiv180401315}
Łukasz Rudnicki and Clemens Gneiting.
\newblock Stabilizable {Gaussian} states.
\newblock \href{https://arxiv.org/pdf/1804.01315v2}{\mbox{arXiv:1804.01315v2}},
  2018.

\bibitem[Linowski et~al.(2022)Linowski, Rudnicki, and Gneiting]{arxiv221212245}
Tomasz Linowski, Łukasz Rudnicki, and Clemens Gneiting.
\newblock Spectral stabilizability.
\newblock \href{https://arxiv.org/pdf/2212.12245v2}{\mbox{arXiv:2212.12245v2}},
  2022.

\end{thebibliography}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}